\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}
\usepackage[a4paper,textwidth=148mm,textheight=233mm,centering]{geometry}
\usepackage{xurl}
\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\title[Recovering discrepancies in product congruences]%
{Recovering discrepancies in product congruences\\
 from signed group sums}
\author{Yuhui Yao}
\dedicatory{December 2026}
\hypersetup{
  pdfauthor={Yuhui Yao},
  pdfsubject={Number theory and random sampling},
  pdfkeywords={Product congruences, modular hyperbolas, uniform recovery, matrix concentration},
  pdftitle={Recovering discrepancies in product congruences from signed group sums}}
\begin{document}

\begin{abstract}
We study the recovery of weighted counts of \(rs\equiv 2\pmod d\)
after subtracting the coprimality main term for each modulus.
The two weights are shared across all moduli. The coordinates have
scales \(X^{0.49}\) and \(X^{0.51}\), and the moduli are odd squarefree
integers of scale \(X^{0.57}\) with a divisor in
\([X^{0.20},X^{0.25}]\).
Each group contains at most \(X^{o(1)}\) moduli. Within a group
of size greater than one, a common factor is fixed and the remaining
\(k\) prime factors range over disjoint sets, with \(k\) fixed.
For every fixed \(A>0\), we sample \(X^{0.08+o(1)}\) group sums
with multiplicative signs. With probability \(1-o(1)\), the same
sample permits recovery with total absolute error
\(O_{A,k}(X/(\log X)^A)\) simultaneously for all weights bounded by one.
We prove stability under additive errors and a matching lower bound
on the exponent for deterministic adaptive strategies, even for
indicator weights.
\end{abstract}
\maketitle

\section{Introduction}

A group of moduli may have exactly the expected number of solutions
to \(rs\equiv 2\pmod d\) even when the individual counts differ widely
from their main terms. Suppose that we can split each group in two
by assigning signs to primes and multiplying the signs along the
prime factors of each modulus. If each measurement gives the
difference between the two sums of discrepancies, how many
measurements suffice to recover the table with small total
absolute error?

The answer depends on the fact that a single pair of weights on the
two coordinate intervals determines all the discrepancies. Write
\(S=X^{0.51}\) for the longer scale and \(T=X^{0.43}\) for the scale
of the complementary factor \(t=(rs-2)/d\). We show that the number
of observations needed for uniform recovery, up to subpolynomial
factors, is
\[
                         S/T=X^{0.08}.
\]
This ratio enters the two bounds in different ways. At a fixed
modulus the solutions form a partial matching. Counting by \(t\)
bounds the degrees across these matchings and hence the variance
of a random measurement. In the other direction, each inspected
modulus meets only \(O(T)\) points of the longer interval.
We pair up a positive proportion of that interval so that exchanging
the members of any pair preserves every coprimality main term.
A congruence modulo \(3\) then separates the counts on many
uninspected moduli.

\subsection{The family of discrepancies}
For a real parameter \(X\) tending to infinity, put
\[
 L=\log X,\qquad R=X^{0.49},\quad S=X^{0.51},\quad
 D=X^{0.57},\quad T=X^{0.43}.
\]
Thus \(RS=DT=X\). Let \(I\) and \(J\) denote the integers in
\((0.74R,0.84R]\) and \((0.85S,1.05S]\), respectively.
Let \(\mathcal D\) consist of the odd squarefree integers \(d\)
in \((D/2,D]\) having a divisor \(u\) with
\[
                        X^{0.20}\le u\le X^{0.25}.
\]
All prime divisors of \(d\) are at most \(X^{0.37}\), since both
\(u\) and \(d/u\) are at most this large. We write \(N=|\mathcal D|\).

For \(d\in\mathcal D\) define an \(I\times J\) matrix
\begin{equation}\label{eq:kernel}
 K_d(r,s)=\mathbf 1_{rs\equiv2\pmod d}
       -\frac{\mathbf 1_{(r,d)=1}\mathbf 1_{(s,d)=1}}{\varphi(d)}.
\end{equation}
Here \((a,b)\) denotes the greatest common divisor and \(\varphi\)
is Euler's totient. For weights \(\alpha\in[-1,1]^I\) and
\(\beta\in[-1,1]^J\) set
\[
 v_d=\alpha^\top K_d\beta,\qquad
 \mathcal V=\{(v_d)_{d\in\mathcal D}:
                     \alpha\in[-1,1]^I,\ \beta\in[-1,1]^J\}.
\]
In particular, when the two weights are prime indicators, the
numerator of the main term after summation is the product of the
two prime counts. The coprimality factors in \eqref{eq:kernel}
are needed for general weights. All vector norms below use
counting measure, and \(\|\cdot\|_{\rm op}\) denotes the Euclidean
operator norm.

\subsection{Observations}
Fix an integer \(k\ge1\) and a partition \(\mathcal P\) of \(\mathcal D\).
Each group \(G\) of size greater than one must admit a common
factor \(x_G\) and pairwise disjoint sets of primes
\(\mathcal P_{G,1},\ldots,\mathcal P_{G,k}\) such that every member
has the form
\[
 d=x_G p_1\cdots p_k,\qquad p_i\in\mathcal P_{G,i}.
\]
We allow any subset of the possible tuples. Write \(n_G=|G|\)
and suppose \(M=\max_G n_G=X^{o(1)}\). For example, choose
\(k\) disjoint prime intervals below \(\exp(L^\theta)\) with
\(0<\theta<1\) fixed. From a modulus having a factor in each
interval remove the least prime divisor in each interval, and
group by the remaining factor. Put the other moduli in singleton
groups. This gives \(M\le\exp(kL^\theta)\).

One measurement selects a group \(G\) and signs
\(\epsilon_p\in\{-1,1\}\) on the primes. Its value is
\begin{equation}\label{eq:read}
 Y_{G,\chi}(v)=\sum_{d\in G}\chi(d)v_d,\qquad
 \chi(d)=\prod_{p\mid d}\epsilon_p.
\end{equation}
Equivalently, we read the difference between the sums on the
positive and negative parts of \(G\). Each measurement may use
a new sign assignment. The partition and the matrices \(K_d\)
are known in advance. The weights are unknown. We count each signed
group sum as one measurement and put no restriction on the cost of
reconstruction.

\subsection{Results}
\begin{theorem}[Simultaneous recovery]\label{thm:upper}
Fix the partition as above. Let \(A>0\) be fixed and set \(m=\lceil X^{0.08}L^{2A+3}\rceil\).
Independently for each of \(m\) measurements, select a group with
probability \(n_G/N\) and then choose independent uniform signs
on the primes. With probability \(1-o(1)\), the measurements
\(Y_i=Y_{G_i,\chi_i}\) satisfy
\begin{equation}\label{eq:recovery}
 \frac{\|v-v'\|_1}{N}
 \ll_k \frac1m\sum_{i=1}^m
       \frac{|Y_i(v)-Y_i(v')|}{\sqrt{n_{G_i}}}+T L^{-A}
\end{equation}
simultaneously for every \(v,v'\in\mathcal V\).
\end{theorem}

\begin{theorem}[Adaptive lower bound]\label{thm:lower}
There are absolute constants \(c,c'>0\) with the following property
for all sufficiently large \(X\). Suppose a deterministic adaptive
strategy inspects at most \(cS/T\) distinct moduli of \(\mathcal D\)
on every input. There are two pairs of indicator weights giving
identical observations whose discrepancy tables have \(\ell^1\)
distance at least \(c'X\). This holds even if the strategy receives,
at each inspected modulus, the full list of selected pairs satisfying
the congruence and the numerical value of the main term.
\end{theorem}

A strategy making \(m\) group measurements can inspect at most
\(mM\) distinct moduli. Hence if \(mM\le cS/T\), the two inputs in
Theorem~\ref{thm:lower} give the same output, and at least one has
total absolute error at least \(c'X/2\). Since \(M=X^{o(1)}\), this
rules out \(m\le X^{0.08-\delta}\) for any fixed \(\delta>0\) if we
require \(o(X)\) error uniformly over indicator weights.
The same conclusion applies to a random design required to succeed
simultaneously for all inputs, by fixing its random choices.
The pair of inputs may depend on those choices, so this argument
leaves open a guarantee in probability for each input separately.

\subsection{Related estimates}
The upper bound uses a multiple Khintchine inequality for each
group and a uniform estimate over the product weights.
The latter follows the approach of Foygel, Salakhutdinov, Shamir
and Srebro~\cite[proof of Theorem~1]{foygel} for sampling matrix entries.
Here one observation involves a sum of congruence matrices, and the
variance estimate depends on the incidence counts in Section~3.
For the converse we use a count of points on a modular hyperbola
twice, first to control the information in one observation and then
to count solutions lost when we exchange paired integers.

\section{The mean of one measurement}

For \(w\in\mathbb R^{\mathcal D}\) let \(w_G\) denote its restriction
to \(G\). Distinct squarefree numbers have different sets of prime
divisors. Consequently
\(\mathbb E_\chi\chi(d)\chi(d')=\mathbf 1_{d=d'}\)
and
\begin{equation}\label{eq:second}
           \mathbb E_\chi |Y_{G,\chi}(w)|^2=\|w_G\|_2^2 .
\end{equation}

\begin{lemma}\label{lem:first}
For each fixed group and every real \(w\),
\[
 3^{-k/2}\|w_G\|_2\le\mathbb E_\chi|Y_{G,\chi}(w)|
                         \le\|w_G\|_2.
\]
\end{lemma}

\begin{proof}
The claim is immediate for a singleton. Otherwise remove the
common sign \(\chi(x_G)\) and extend the coefficient array by zero
on missing tuples. The result is a multilinear form in \(k\)
independent families of signs. Its fourth moment is at most
\(3^k\|w_G\|_2^4\). Indeed, writing the form as
\(\sum_p\epsilon_p B_p\) in the first family, its conditional fourth
moment is bounded by \(3(\sum_p B_p^2)^2\) by expansion. The
inequality
\(\mathbb E B_p^2 B_q^2\le
(\mathbb E B_p^4\,\mathbb E B_q^4)^{1/2}\)
then gives the claim by induction on the number of families.
Interpolate with \eqref{eq:second} using
\(\|Y\|_{L^2}^3\le\|Y\|_{L^1}\|Y\|_{L^4}^2\)
for the lower bound, and apply Cauchy--Schwarz for the upper bound.
\end{proof}

The sharp multiple Khintchine inequality
\cite[Theorem~3.4]{khintchine} gives the stronger factor
\(2^{-k/2}\). We only need a positive constant depending on \(k\).

Write the normalized measurement and its associated matrix as
\[
 Z[w]=\frac{Y_{G,\chi}(w)}{\sqrt{n_G}},\qquad
 Z=\frac1{\sqrt{n_G}}\sum_{d\in G}\chi(d)K_d.
\]
In particular \(Z[v]=\alpha^\top Z\beta\) for an input represented
by \(\alpha,\beta\). Averaging Lemma~\ref{lem:first} over the
group gives
\begin{equation}\label{eq:mean}
 \mathbb E|Z[w]|\ \ge\
 \frac{3^{-k/2}}{N}\sum_{G\in\mathcal P}\sqrt{n_G}\|w_G\|_2
 \ \ge\ 3^{-k/2}\frac{\|w\|_1}{N}.
\end{equation}
This estimate holds for every table. To approximate the expectation
uniformly from a single sample we now use the shared product weights.

\section{Uniform approximation of the mean}

\subsection{Degree and variance bounds}
First, \(N\asymp D\). To see the lower bound, take \(d=pv\)
with \(p\) prime in \([X^{0.20},X^{0.24}]\) and
\(v\in(D/(2p),D/p]\) odd and squarefree with \(p\nmid v\).
For each such \(p\) there are \(\gg D/p\) choices, since
\[
 \sum_{\substack{n\le y\\2\nmid n}}\mu^2(n)
 =\frac y2\prod_{\ell\ {\rm odd\ prime}}(1-\ell^{-2})+O(\sqrt y)
\]
by the identity \(\mu^2(n)=\sum_{b^2\mid n}\mu(b)\), and deleting
multiples of \(p\) costs \(O(D/p^2)\) choices. The sum of \(1/p\)
over this range is \(\asymp 1\) by the prime number theorem and
partial summation. Each modulus occurs at most twice.

Write \(K_d=P_d-B_d\), in the order of \eqref{eq:kernel}.
The congruence implies that both coordinates are units modulo \(d\).
Each interval has length less than \(d\), so fixing either coordinate
determines at most one value of the other. Thus \(P_d\) is a partial
permutation matrix and both \(P_dP_d^\top\) and \(P_d^\top P_d\)
are diagonal projections. Also
\[
 \|B_d\|_{\rm op}\le\frac{\sqrt{|I||J|}}{\varphi(d)}
             \ll X^{-0.07}L,\qquad \|K_d\|_{\rm op}\le2.
\]
The bound \(d/\varphi(d)\ll L\) follows from
\(\prod_{p\mid d}(1-p^{-2})^{-1}\ll1\) and
\(\prod_{p\mid d}(1+1/p)\le\sum_{n\le d}1/n\).

Fix \(r\). Every solution gives \(rs=2+dt\) with
\(0.6T<t\le2T\). For a given \(t\), solvability requires
\((r,t)\le2\), and \(s\) occupies at most two classes modulo \(t\).
The pair \((s,t)\) determines \(d\). Summing and then interchanging
the roles of the coordinates gives
\[
 \max_r\sum_{d,s}P_d(r,s)\ll\sum_{0.6T<t\le2T}(1+S/t)\ll S,
 \qquad \max_s\sum_{d,r}P_d(r,s)\ll R.
\]
By the sign orthogonality used in \eqref{eq:second},
\[
 \mathbb E ZZ^\top=\frac1N\sum_d K_d K_d^\top,\qquad
 \mathbb E Z^\top Z=\frac1N\sum_d K_d^\top K_d.
\]
Apply \(K_dK_d^\top\preceq2P_dP_d^\top+2B_dB_d^\top\) in the
positive semidefinite order and use the analogous inequality for
the transpose. Since \(X^{-0.14}L^2=o(R/D)\), this yields
\begin{equation}\label{eq:var}
 \|\mathbb E ZZ^\top\|_{\rm op}\ll S/D,\qquad
 \|\mathbb E Z^\top Z\|_{\rm op}\ll R/D,\qquad
 \|Z\|_{\rm op}\le2\sqrt M.
\end{equation}

\subsection{Symmetrization and concentration}
Let \(Z_i\) be independent copies of \(Z\). Put
\(\mathcal W=\mathcal V-\mathcal V\) and
\[
 \mathcal E_m=\sup_{w\in\mathcal W}
 \left|\frac1m\sum_i |Z_i[w]|-\mathbb E|Z[w]|\right|.
\]
We give the symmetrization and contraction argument for this class
(cf.~\cite[Theorems~8 and~12]{bartlett}).
Using an independent second sample, move its expectation outside
the supremum by Jensen's inequality. Interchange each pair of
observations independently with probability \(1/2\). With independent
uniform signs \(\zeta_i\), the triangle inequality and contraction give
\[
 \mathbb E\mathcal E_m
 \le\frac2m\,\mathbb E\sup_w
          \left|\sum_i\zeta_i |Z_i[w]|\right|
 \le\frac4m\,\mathbb E\sup_w\sum_i\zeta_i Z_i[w].
\]
For the second step, split the outer absolute value into its two
signs, at a cost of at most two since \(0\in\mathcal W\).
Fix all signs but the \(i\)-th, write the remaining terms as \(a_w\)
and set \(z_w=Z_i[w]\). The conditional mean of the supremum is
\[
 \tfrac12\sup_{w,w'}(a_w+a_{w'}+|z_w|-|z_{w'}|)
 \le \tfrac12\sup_{w,w'}(a_w+a_{w'}+|z_w-z_{w'}|).
\]
By symmetry in \(w,w'\) we can remove the last absolute value on
the right. This is the mean with \(|z_w|\) replaced by \(z_w\).
Iterating proves the contraction step.

For each \(w=v-v'\) the resulting sum is the difference of two
bilinear forms in the same matrix. Each pair of weights has product
of Euclidean norms at most \(\sqrt{|I||J|}\). It follows that
\begin{equation}\label{eq:rad}
       \mathbb E\mathcal E_m\ll\frac{\sqrt X}{m}
             \mathbb E\left\|\sum_i\zeta_i Z_i\right\|_{\rm op}.
\end{equation}
Set \(V_0=CmS/D\) with \(C\) a sufficiently large absolute
constant. By \eqref{eq:var}, \(V_0\) bounds both matrix variance
parameters for the independent centered summands \(\zeta_iZ_i\).
Tropp's rectangular matrix Bernstein inequality
\cite[Theorem 1.6]{tropp} gives, for \(u>0\),
\[
 \Pr\left(\left\|\sum_i\zeta_iZ_i\right\|_{\rm op}\ge u\right)
 \le (|I|+|J|)\exp\left(-\frac{u^2}{2(V_0+2\sqrt M u/3)}\right).
\]
For \(y\ge0\), take
\(u=C'(\sqrt{V_0(L+y)}+\sqrt M(L+y))\).
A sufficiently large absolute \(C'\) makes the right-hand side
at most \(e^{-y}\). Integrating this tail and using \eqref{eq:rad}
gives
\[
 \mathbb E\mathcal E_m
 \ll\sqrt X\left(\sqrt{\frac{S L}{Dm}}+\frac{\sqrt M L}m\right)
 \ll T L^{-A-1}+X^{0.42+o(1)} .
\]
Here \(XS/(DT^2)=S/T=X^{0.08}\), which accounts for the
power of \(X\) in the sample size. Markov's inequality now gives
\(\mathcal E_m\le TL^{-A}\) with probability \(1-o(1)\).
Together with \eqref{eq:mean} this proves Theorem~\ref{thm:upper}.

\subsection{Noise and balanced measurements}
Suppose \(b_i=Y_i(v)+e_i\). On the compact set \(\mathcal V\),
choose a minimizer \(\widehat v\) of
\(\sum_i|Y_i(v')-b_i|/\sqrt{n_{G_i}}\).
Comparison with \(v\) and the triangle inequality in
\eqref{eq:recovery} give
\begin{equation}\label{eq:noise}
 \|\widehat v-v\|_1
 \ll_k XL^{-A}+\frac Dm\sum_i\frac{|e_i|}{\sqrt{n_{G_i}}}.
\end{equation}
This argument gives no bound on the cost of finding the minimizer.
The estimate is a statement about access to measurement values.
In particular, the identity
\[
 N\,\mathbb E|Z[v]|=
      \sum_G\sqrt{n_G}\,\mathbb E_\chi|Y_{G,\chi}(v)|
\]
shows where a square-root weight must be accounted for when
applying an estimate for unweighted sums of absolute measurements.

For \(n_G\ge100\cdot3^k\), one may insist that both sign classes
contain at least \(n_G/4\) elements. Conditional on the group,
resample the signs until this holds. Apply \eqref{eq:second} to the
all-ones vector to see that the rejection probability is at most
\(4/n_G\). By Cauchy--Schwarz the discarded part of the first
moment is at most \(2\|w_G\|_2/\sqrt{n_G}\). Consequently the
lower bound in \eqref{eq:mean} retains at least half its value.
The two matrix second moments in \eqref{eq:var} increase by at
most a factor of two in the positive semidefinite order. This
proves the same recovery bound for the modified sampling rule.

\section{The adaptive lower bound}

We prove Theorem~\ref{thm:lower} in three steps. First we construct
pairs in \(J\) that the coprimality main terms cannot distinguish.
We then fix the pairs touched by the queries and exchange the other
pairs. Finally, we count the solutions lost on exchanging those
pairs. Throughout the proof the weight on the short interval is fixed.

\subsection{Pairs with identical coprimality data}
Fix the short-coordinate set
\(I_0=\{r\in I:r\equiv5\pmod6\}\).
In \([0.90S,0.91S]\) we construct \(\gg S\) disjoint pairs
\(s_\pm=w h_\pm\), where \(h_\pm\) are prime and
\[
 X^{0.01}\le w\le X^{0.10},\qquad (w,6)=1,\qquad
 \frac{\varphi(w)}{w}\ge c_0,\qquad s_\pm\equiv\pm1\pmod3.
\]
Here \(c_0>0\) is a sufficiently small absolute constant.
Indeed, the identity \(w/\varphi(w)=\sum_{a\mid w}\mu^2(a)/\varphi(a)\)
gives
\[
 \sum_{w\le W}\frac{w}{\varphi(w)}
 \le W\prod_p\left(1+\frac1{p(p-1)}\right)\ll W.
\]
On each sufficiently large dyadic interval a positive proportion
of integers are coprime to 6. Deleting those with
\(w/\varphi(w)>1/c_0\) still leaves a positive proportion. Thus
the eligible \(w\) have reciprocal sum \(\gg L\).
For each eligible \(w\), take primes \(h_\pm\) in
\([0.90S/w,0.91S/w]\) with \(h_\pm\equiv\pm w^{-1}\pmod3\).
Pair distinct primes in one class with distinct primes in the other.
The prime number theorem for these two classes
\cite[Corollary~20]{vaughan} gives \(\gg S/(wL)\) pairs for each
\(w\), uniformly since \(S/w\ge X^{0.41}\).
Each \(h_\pm\gg X^{0.41}\) is the unique prime factor of
\(s_\pm\) exceeding \(X^{0.37}\). Hence different \(w\)'s produce
distinct integers and, for every \(d\in\mathcal D\),
\[
                   (s_+,d)=(w,d)=(s_-,d).
\]

\subsection{Preserving the transcript}
We use the rectangular modular hyperbola estimate
\cite[equation (10)]{shparlinski}
\begin{equation}\label{eq:hyper}
 \#\{(a,b)\in H_1\times H_2:ab\equiv h\pmod q\}
 =\frac{\varphi(q)}{q^2}|H_1||H_2|+O(q^{1/2+o(1)}).
\end{equation}
Here \((h,q)=1\) and \(H_1,H_2\) are intervals of consecutive
integers, each of cardinality at most \(q\). The error is uniform
in the translations and the invertible residue.

Run the strategy on the indicators of \(I_0\) and of the set of
all positive members \(s_+\). Freeze any pair for which either member
forms a solution with some \(r\in I_0\) at an inspected modulus.
By \eqref{eq:hyper} the full rectangle has
\(O(X/d+d^{1/2+o(1)})=O(T)\) solutions at each such modulus.
If at most \(cS/T\) moduli have been inspected and \(c\) is
sufficiently small, \(\gg S\) pairs remain unfrozen. Replace
the positive member of every unfrozen pair by its negative
member. All previously inspected solution sets and coprimality
main terms agree. Induction on the steps of the deterministic
strategy shows that its entire transcript agrees on the two inputs.

\subsection{Separation on the remaining moduli}
For \(3\mid d\), no negative member forms a solution with \(I_0\),
since their product is \(1\pmod3\). We prove that the removed
positive members account for \(\gg X\) solutions on such moduli.

Fix one removed \(s=s_+\) and a prime \(u\in[X^{0.20},X^{0.21}]\).
As \(s=wh_+\), we have \((3u,s)=1\). Consider
\[
 \begin{gathered}
  d=3uv\in[0.795D,0.80D],\qquad t\in[0.88T,0.90T],\\
  (v,6)=1,\qquad 2\nmid t .
 \end{gathered}
\]
Each solution of \(3uvt\equiv-2\pmod s\) gives an integer
\(r=(2+3uvt)/s\). This integer is odd and is \(2\pmod3\).
It belongs to \(I\) for large \(X\), since
\[
 0.795\cdot0.88/0.91>0.74,\qquad
 0.80\cdot0.90/0.90<0.84.
\]

Write \(V=0.005D/(3u)\) for the real length of the interval for
\(v\). Both intervals have length less than \(s\). Since \((s,6)=1\),
we may impose \((v,6)=1\) and \(2\nmid t\) by inclusion-exclusion
in \eqref{eq:hyper}. The number of solutions is
\[
 M_{s,u}+O(X^{0.255+o(1)}),\qquad
 M_{s,u}=\frac16\,V(0.02T)\frac{\varphi(s)}{s^2}
                 \gg VT/s\gg X^{0.28}.
\]
Indeed, \(\varphi(s)/s=(\varphi(w)/w)(1-1/h_+)\gg1\) and
\(VT/s\gg X^{0.57-0.21+0.43-0.51}=X^{0.28}\).
Replacing interval cardinalities by their real lengths costs
\(O(1)\) per term.

\subsection{The squarefree restriction}
For each prime \(5\le p\le X^{0.01}\) subtract the count with
\(p^2\mid v\). There are no such solutions if \(p\mid s\).
Otherwise, factoring out \(p^2\) gives main term \(M_{s,u}/p^2\)
and the same error per prime. The combined error is
\(O(X^{0.265+o(1)})\). Since \(\sum_{n\ge5}n^{-2}<1\), at least
a fixed positive multiple of \(VT/s\) solutions remain.

Let \(J_+\) be the set of removed positive members.
Each \(s\in J_+\) contributes \(\gg DT/(us)\) solutions for
each such prime \(u\). Since \(|J_+|\gg S\), the total count is
\[
 \gg DT\left(\sum_{s\in J_+}\frac1s\right)
       \left(\sum_{\substack{X^{0.20}\le u\le X^{0.21}\\u\ {\rm prime}}}
       \frac1u\right)
 \gg DT=X.
\]
Here the second sum tends to \(\log(0.21/0.20)>0\).
Each \(d\) admits at most two choices of \(u\), since three
such prime factors would have product at least \(X^{0.60}\).
Also \(r,s,d\) determine \(t\).

It remains to discard moduli divisible by \(p^2\) for some
\(p>X^{0.01}\), including the case \(u\mid v\). There are at most
\(\sum_{n>X^{0.01}}D/n^2\ll DX^{-0.01}\) such moduli.
Each costs \(O(T)\) solutions by \eqref{eq:hyper}, for a total
loss of \(O(X^{0.99})\). All remaining moduli belong to
\(\mathcal D\).

Write \(v\) and \(v'\) for the tables before and after the exchange.
On moduli divisible by \(3\) the exchange removes \(\gg X\)
distinct solutions in total, creates none, and leaves the main terms
unchanged. Consequently
\[
 \|v-v'\|_1 \ \ge\
 \sum_{\substack{d\in\mathcal D\\3\mid d}}(v_d-v'_d)
 \ \gg\ X.
\]
This proves Theorem~\ref{thm:lower}.

\section*{Provenance}
The author has checked and understood parts of the proofs.
For this revision, OpenAI Codex was used to conduct independent
reviews of all proofs, to check the literature for prior results
and missing citations, and to revise the title, abstract,
introduction and mathematical exposition.


\begin{thebibliography}{9}
\bibitem{bartlett}
P.~L. Bartlett and S. Mendelson,
\href{https://jmlr.org/papers/v3/bartlett02a.html}{\textit{Rademacher and Gaussian complexities:
Risk bounds and structural results}},
J. Mach. Learn. Res. \textbf{3} (2002), 463--482.

\bibitem{foygel}
R. Foygel, R. Salakhutdinov, O. Shamir and N. Srebro,
\href{https://proceedings.neurips.cc/paper_files/paper/2011/hash/f47330643ae134ca204bf6b2481fec47-Abstract.html}{\textit{Learning with the weighted trace-norm under arbitrary sampling distributions}},
Adv. Neural Inf. Process. Syst. \textbf{24} (2011).

\bibitem{khintchine}
D. N\'u\~nez-Alarc\'on and D.~M. Serrano-Rodr\'iguez,
\href{https://doi.org/10.1080/03081087.2018.1491523}{\textit{The best constants in the multiple Khintchine inequality}},
Linear Multilinear Algebra \textbf{67} (2019), 2325--2344.
\href{https://arxiv.org/abs/1704.01029v4}{arXiv:1704.01029v4}.

\bibitem{shparlinski}
I.~E. Shparlinski,
\href{https://doi.org/10.1007/s11537-012-1140-8}{\textit{Modular hyperbolas}},
Jpn. J. Math. \textbf{7} (2012), 235--294.
\href{https://arxiv.org/abs/1103.2879v4}{arXiv:1103.2879v4}.

\bibitem{tropp}
J.~A. Tropp,
\href{https://doi.org/10.1007/s10208-011-9099-z}{\textit{User-friendly tail bounds for sums of random matrices}},
Found. Comput. Math. \textbf{12} (2012), 389--434.
\href{https://arxiv.org/abs/1004.4389v7}{arXiv:1004.4389v7}.

\bibitem{vaughan}
R.~C. Vaughan,
\href{https://personal.science.psu.edu/rcv4/568s20/568chapter11.pdf}{\textit{Primes in arithmetic progressions --- II}},
Math 568, Pennsylvania State University, Spring 2020, Chapter~11.
\end{thebibliography}
\end{document}